\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,array,enumitem}
\usepackage[hmargin=28mm,vmargin=22mm]{geometry}
\usepackage{xcolor,caption}
\definecolor{petrol}{HTML}{075D65}
\usepackage[colorlinks,allcolors=petrol]{hyperref}
\hypersetup{
  pdftitle={EFX allocations for three agents and up to twelve additive chores},
  pdfauthor={Fabien Stepho},
  pdfsubject={EFX allocations of indivisible chores for three agents},
  pdfkeywords={fair division, indivisible chores, EFX, three agents, computer-assisted proof}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\arx}[2]{\href{https://arxiv.org/abs/#1#2}{arXiv:#1#2}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}

\setlist[enumerate]{label=\textup{(\alph*)},itemsep=2pt,topsep=4pt}
\title{\vspace{-14mm}\Large EFX allocations for three agents and up to twelve additive chores}
\author{Fabien Stepho\\[2pt]
 \small Independent researcher, France \quad
 \href{https://orcid.org/0009-0006-6271-2275}{ORCID 0009-0006-6271-2275}\\
 \small\href{mailto:stepho.fabien.research@gmail.com}{stepho.fabien.research@gmail.com}}
\date{\normalsize 1 January 2027}

\begin{document}
\maketitle
\begin{abstract}
\noindent Three agents divide indivisible chores with nonnegative additive
costs. An allocation is EFX if nobody would prefer another agent's pile after
deleting any one chore from their own. We prove that an EFX allocation exists
whenever there are at most twelve chores. The best earlier bound was ten. Xiao's
reduction puts three chores aside and adds them to an EFX allocation of the others
in which a prescribed agent holds a cheapest pile. When eight chores remain, there may be no EFX
allocation of this kind. We give a second configuration to which the three chores
can be added. It is a partition into three piles, in increasing order of cost for the prescribed agent,
such that, in the sense of EFX, this agent accepts either of the first two and another agent either of the last two. The third
agent then chooses first. We give a short proof that the three chores can be added, whatever the number of
remaining chores. An exhaustive computation shows that with nine remaining
chores, whichever agent is prescribed, one of the two configurations exists. The written
proofs are formalized in Lean. The computation enters there as a hypothesis, which was
verified by running a compiled checker. As a Lean function, this checker is proved correct.
\end{abstract}

\section{Nine chores, then three more}

Three flatmates $A,B,C$ share a list of chores. Each has their own cost for
every chore. Costs are nonnegative and add up, so the cost to $A$ of a pile
$X$ is $A(X)=\sum_{g\in X}A(g)$. We write $i(X)$ in the same way for any agent
$i$. Every chore
goes to exactly one person. The allocation is \emph{EFX} (envy-free up to any
chore) if, whichever single chore is deleted from a person's own pile, what is
left costs that person no more than either of the other two piles. A chore of
cost zero may be deleted too.

\begin{theorem}\label{thm:twelve}
Every instance with three agents, nonnegative additive costs and at most
twelve chores has an EFX allocation.
\end{theorem}

For goods, where more is better, three agents with additive valuations always have
an EFX allocation~\cite{CGM}. For chores, EFX allocations can fail to exist with
four or more agents~\cite[Theorem~1]{HT}. With three agents they can fail to exist for
superadditive costs, already with six chores~\cite{CS}. For additive costs the question is open.
For three agents with additive costs, existence is known for at most six chores by Kobayashi, Mahara and
Sakamoto~\cite[Theorem~3.1]{KMS}, for seven and eight by Zhang~\cite{Z8}, for
nine by an anonymous project and by Wang~\cite{N,W}, and for ten by
Xiao~\cite{X}. Some special cases are known for any number of chores, for example when the cost
matrix has rank at most two~\cite{Z}, or when two agents use at most three
different costs each~\cite{X2}.

\begin{table}[!ht]
\centering
\begin{tabular}{@{}c*{9}{r}@{\hspace{2.2em}}*{3}{r}@{}}
\toprule
 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & $a$ & $b$ & $c$\\
\midrule
$A$ & 3 & 7 & 11 & 13 & 17 & 23 & 37 & 42 & 42 & 1 & 2 & 3\\
$B$ & 2 & 8 & 510 & 359 & 1200 & 10 & 202 & 54 & 54 & 3 & 1 & 2\\
$C$ & 4 & 2 & 287 & 82 & 121 & 2 & 49 & 13 & 13 & 3 & 2 & 1\\
\bottomrule
\end{tabular}
\caption{Nine chores, then three more. No EFX allocation of the first nine
gives $A$ a cheapest pile.}
\label{tab:costs}
\end{table}

Xiao's proof puts three chores aside, shares the others, and then puts the
three back. Table~\ref{tab:costs} shows where this gets stuck. The chores
$a,b,c$ are the cheapest of all twelve for $A$, $B$, $C$ respectively. Agent $B$
prefers $c$ to $a$, and $C$ prefers $b$ to $a$. In this situation Xiao's lemma, stated as (R2) in
Section~\ref{sec:reduction}, needs an EFX allocation of the first nine
chores in which the remaining agent, $A$, holds a pile that is cheapest for
$A$. There is none: of the $3^9=19\,683$ allocations eighteen are EFX, and $A$ has a
cheapest pile in none of them.

Instead of looking for one, take the piles
\[
S=\{5,9\},\qquad T=\{3,6,8\},\qquad U=\{1,2,4,7\}.
\]
For $A$ the three piles cost $59$, $76$ and $60$ respectively. Agent $A$ would be content with $S$, which is the cheapest,
and also with $U$, which costs at most $57$ once a chore is deleted. For $B$ they
cost $1254$, $574$ and $571$. Agent $B$ would be content with $U$, which is the cheapest, and also with
$T$, which costs at most $564$ after a deletion. So whichever pile $C$ takes, $A$ and
$B$ can divide the other two.

Now put $a$ on $S$ and $b$ on $U$, and let $C$ choose. For $C$ the three piles
cost $137$, $302$ and $139$, so $C$ takes the first. Since $C$ prefers $b$ to $a$, we may
exchange these two chores, and we add $c$ to the pile of $C$. Then
$A$ takes $\{1,2,4,7,a\}$, $B$ takes $\{3,6,8\}$, $C$ has $\{5,9,b,c\}$, and this
allocation of the twelve chores is EFX. Other costs may require other
places for $a$ and $b$, and the proof of Proposition~\ref{prop:second} says which.

The appendix proves, without computation, the two earlier results that we use to put chores back. One of them had a
computer-assisted proof. Apart from the computation for nine chores, the paper is self-contained.

\section{Two starts}\label{sec:starts}

Fix a partition of the chores into three piles, some possibly empty. A pile is
\emph{cheapest} for agent $i$ if it costs $i$ no more than either of the other
two. Agent $i$ \emph{accepts} a pile $X$ if $i(X\setminus\{g\})\le i(Y)$ for
every $g\in X$ and every other pile $Y$. (Piles are often called bundles, and a pile that $i$ accepts is
said to be EFX-feasible for $i$.) An allocation is EFX exactly when all
three agents accept their piles. A cheapest pile is always accepted. We use two
facts. The first is part of \cite[Lemma~2.4]{KMS}. The second is used by
Xiao~\cite{X}, who takes it from~\cite{N}.
\begin{enumerate}[label=\textup{(F\arabic*)},leftmargin=3em]
\item If $i$ accepts $X$, this remains true when chores are added to the other
piles.
\item Let $h$ be a cheapest chore for $i$ among all the chores. An allocation that is
EFX when the cost $i(h)$ is replaced by $0$ is also EFX for the true costs. If $i$
holds $h$, deleting $h$ leaves the most, and it leaves the same in both cases. If
not, the true costs only make the pile of someone else more expensive for $i$.
\end{enumerate}

Let $d$ be an agent. We consider two ways to start.

\smallskip\noindent\emph{First start for $d$.} An EFX allocation in which $d$ holds a
cheapest pile.

\smallskip\noindent\emph{Second start for $d$.} A partition into three piles $S,T,U$ and an
agent $e\ne d$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $d(S)\le d(U)\le d(T)$, and $d$ accepts $U$;
\item $e$ accepts $T$ and $U$.
\end{enumerate}
There is no condition on the third agent. In the example $d=A$ and $e=B$.

Neither start implies the other. The first nine chores of Table~\ref{tab:costs} have a second start for
$A$ and no first one. With five chores that cost $(88,97,76,72,79)$ to $A$, $(3,4,5,5,1)$ to $B$ and
$(2,36,46,22,28)$ to $C$, there is a first start for $A$ and no second one.

\begin{lemma}\label{lem:efx}
A partition as in the second start gives an EFX allocation of the same chores.
\end{lemma}

\begin{proof}
Let the third agent take a cheapest pile. If it is $S$, give $U$ to $d$ and $T$ to $e$. If it is
$T$, give $S$ to $d$ and $U$ to $e$. If it is $U$, give $S$ to $d$ and $T$ to $e$.
\end{proof}

Letting one agent choose among three piles, when each of the others accepts two of them and not the
same two, is a known device. Akrami et al.\ use it for goods~\cite{ACG}, Yin and Mehta for
chores~\cite[Section~3]{YM}, and Stinga for approximately EFX allocations of chores~\cite{St}. The
next result says that three chores can be added to a second start for $d$, when each of the other two agents finds the chore of the other no more
expensive than that of $d$.

\begin{proposition}\label{prop:second}
For each agent $i$ let $g_i$ be a cheapest chore for $i$ among all chores, and
suppose that the three are distinct. Let $d$ be an agent and let $j,k$ be the two others, with
$j(g_k)\le j(g_d)$ and $k(g_j)\le k(g_d)$. If the
chores other than $g_A,g_B,g_C$ have a
second start for $d$, then all the chores have an EFX allocation.
\end{proposition}

\begin{proof}
Name the agents so that $d=A$, $e=B$ and $C$ is the third one, and write $a,b,c$ for
their chores. We know that $C(b)\le C(a)$. By
(F2) we may suppose that $A(a)=B(b)=C(c)=0$.

We write $S+ab\mid T\mid U+c$ for the allocation giving $S\cup\{a,b\}$ to $A$, $T$ to
$B$ and $U\cup\{c\}$ to $C$. In each case below we put $a$ and $b$ on two piles, or on the
same one, and \emph{let $C$ choose}: $C$ takes a cheapest pile among the three and adds
$c$ to it, which costs $C$ nothing. We must then divide the other two piles between $A$ and $B$.

Where should $a$ and $b$ go? If $S$ remains cheapest for $A$ with both chores, we put both there. Otherwise
$A(U)<A(S)+A(b)$. Then, among $S$ and $U$, the pile that receives $a$ becomes a cheapest pile for $A$ when
$b$ goes to the other one, whichever it is. So we may let $B$ decide. This gives three cases, and we use the first that applies.
\begin{enumerate}[label=\textup{\arabic*.},leftmargin=2.2em]
\item $A(S)+A(b)\le A(U)$.
\item $B(T)$ is at most $B(S)+B(a)$ and $B(U)$.
\item The smaller of $B(S)+B(a)$ and $B(U)$ is at most $B(T)$. Let $P=S$ and $R=U$ if it is $B(S)+B(a)$, and
$P=U$ and $R=S$ if it is $B(U)$.
\end{enumerate}
\begin{center}\small
\begin{tabular}{@{}c@{\hspace{1.4em}}l@{\hspace{1.6em}}l@{\hspace{1.4em}}l@{\hspace{1.4em}}l@{}}
\toprule
 & $C$ chooses in & $C$ takes the first & the second & the third\\
\midrule
1 & $S+ab\,,\;T\,,\;U$ & $U\mid T\mid S+abc$ & $S+ab\mid U\mid T+c$ & $S+ab\mid T\mid U+c$\\
2 & $S+a\,,\;T+b\,,\;U$ & $U\mid T+b\mid S+ac$ & $S+a\mid U\mid T+bc$ & $S+a\mid T+b\mid U+c$\\
3 & $P+b\,,\;T\,,\;R+a$ & $R+a\mid T\mid P+bc$ & $R+a\mid P+b\mid T+c$ & $P+a\mid T\mid R+bc\;(*)$\\
\bottomrule
\end{tabular}
\end{center}
One of the last two cases always applies. These allocations are all EFX. Agent $C$ has the chosen pile with $c$. In the
allocation marked~$(*)$, $a$ and $b$ have then changed places. This makes the pile of $C$ no
more expensive for $C$, and the other piles no cheaper, because $C(b)\le C(a)$.
Agents $A$ and $B$ receive a cheapest pile, or an old pile with nothing
added. In the latter case the pile is $U$ for $A$, and $T$ or $U$ for $B$, which they accept by (F1).
The cheapest piles given to $A$ are $S+ab$ in case~1, $S+a$ in case~2, and in case~3 the pile with $a$, as
$A(S)\le A(U)\le A(T)$ and $A(U)<A(S)+A(b)$. Those given to $B$ are $T+b$ in case~2 and, when $C$ takes $T$,
$P+b$ in case~3, by the choice of the case.
\end{proof}

The Peeling Lemma of~\cite[Theorem~1]{T} also puts back a cheapest chore for each of several agents. It
requires that each of these agents hold a cheapest pile or a pile that
all agents accept. For the three agents of our example, no EFX allocation of the first nine chores
does this. When two agents have at most three different costs each, Xiao also puts three chores back
under a bound on how much an agent's pile exceeds the others~\cite[Section~5.1]{X2}. For goods, Bu et
al.\ complete partial EFX allocations in which one agent could also take the pile of
another~\cite[Theorem~9(i)]{BHJT}.

\section{The reduction}\label{sec:reduction}

For $m\ge0$, let $Q(m)$ be the following statement: \emph{for every instance
with $m$ chores and every agent $d$, there is a first or a second
start for $d$.}

\begin{proposition}\label{prop:reduction}
If $Q(m)$ holds, then every instance with at most $m+3$ chores has an EFX
allocation.
\end{proposition}

The version in which only the first start is allowed is due to
Xiao~\cite[Proposition~2]{X}, and we follow his proof. It uses two results on
putting chores back.
\begin{enumerate}[label=\textup{(R\arabic*)},leftmargin=3em]
\item If a chore is a cheapest one for two of the three agents and the other
chores have an EFX allocation, then so do all the
chores~\cite[Lemma~4.2]{KMS}.
\item For each agent $i$ let $g_i$ be a cheapest chore for $i$ among all chores,
and suppose that the three are distinct. Agent $i$ points to an agent $j\ne i$
for which $i(g_j)$ is smallest, ties being broken arbitrarily. Let $d$ be an agent
who does not belong to a pair of agents pointing to each other. If the other chores have an
EFX allocation in which $d$ holds a cheapest pile, then all the chores have
an EFX allocation~\cite[Lemma~3]{X}.
\end{enumerate}
Xiao's proof of (R2) is computer-assisted. The appendix proves (R1) and
(R2) without computation. When the three arrows form a cycle, any EFX allocation of
the other chores will do, as Xiao shows. Indeed, let each agent point to the holder of
one of their cheapest piles. Exchanging the piles along a cycle of these new arrows
leaves an EFX allocation in which somebody holds a cheapest pile, and (R2) applies with
this agent as $d$.

\begin{proof}[Proof of Proposition~\ref{prop:reduction}]
First, $Q(m)$ implies $Q(s)$ for $s\le m$. Add $m-s$ chores of cost zero for
everyone, apply $Q(m)$ and erase them. The cost of every pile is unchanged, so
cheapest piles remain cheapest. For every remaining chore, the inequalities that
express acceptance are unchanged too. By Lemma~\ref{lem:efx}, $Q(s)$ gives an EFX
allocation for every instance with $s\le m$ chores.

Now let $m<n\le m+3$ and assume the result for $n-1$ chores. If some chore is a
cheapest one for two agents, remove it and use (R1). Otherwise the sets of
cheapest chores of the three agents are disjoint. Choose $g_A,g_B,g_C$, one in
each, and draw the arrows of (R2). At most $m$ chores remain. If the arrows form a
cycle, any EFX allocation of these chores will do, and there is one. Otherwise
two agents point to each other. Let $d$ be the third one, and apply $Q(n-3)$ to the
remaining chores. With a first start we apply (R2),
and with a second start Proposition~\ref{prop:second}.
\end{proof}

\section{Nine chores}\label{sec:nine}

An EFX allocation that gives a prescribed agent a cheapest pile exists for up to seven
chores, but not always for eight~\cite{D,X}, so Xiao's method stops at ten. For
eight chores Szab\'o~\cite{Sz} found with a solver that it exists when the agents have
three different cheapest chores. But the chores that remain when three are put aside need not have
this property. The second start takes the method to twelve.

\begin{theorem}\label{thm:nine}
$Q(9)$ holds.
\end{theorem}

Theorem~\ref{thm:twelve} follows from Theorem~\ref{thm:nine} and
Proposition~\ref{prop:reduction}. The proof of Theorem~\ref{thm:nine} is an
exhaustive computation. We describe what is computed and why it covers all real
costs.

\paragraph{Only comparisons matter.}
By symmetry let $d=A$, and suppose that neither start is available for some
costs.
Then every allocation $(X,Y,Z)$ to $A,B,C$ violates a condition, which means
that at least one of the following strict inequalities holds:
\[
A(Y)<A(X),\quad A(Z)<A(X),\quad
B(W)<B(Y\setminus\{g\}),\quad C(W')<C(Z\setminus\{g'\}),
\]
with $g\in Y$, $W\in\{X,Z\}$, $g'\in Z$ and $W'\in\{X,Y\}$. Likewise, a
partition with named piles $S,T,U$ and an agent $e\in\{B,C\}$ is not a second start
exactly when one of
\[
A(U)<A(S),\ \ A(T)<A(U),\ \ A(S)<A(U\setminus\{g\}),\ \
e(W)<e(T\setminus\{h\}),\ \ e(W')<e(U\setminus\{g\})
\]
holds, with $g\in U$, $h\in T$, $W\in\{S,U\}$ and $W'\in\{S,T\}$. Finitely many strict inequalities
survive a small change of the costs. So we may assume that all costs are
positive and that, for each agent, distinct sets of chores have distinct costs.
Every inequality above compares two disjoint sets, and its truth is known when
one of them is empty. For each agent and each of
the $9330$ unordered pairs $\{X,Y\}$ of disjoint nonempty sets, one Boolean
variable records which set is cheaper. This gives $27\,990$ variables. Each
allocation and each choice of $S,T,U,e$ becomes a clause that must be true. When
a pile is empty and the costs are positive the clause is true anyway, which
leaves $18\,150$ allocations and $36\,300$ choices of $S,T,U,e$. Boolean encodings
of this kind have been used for EFX with goods by Akrami et al.~\cite{AM}.

\paragraph{Constraints from additivity.}
An assignment of the variables need not come from costs. We add clauses that
every assignment coming from costs satisfies. Some are written down in advance:
a set becomes cheaper when a chore is removed or replaced by a cheaper one,
adding a cheaper chore to the cheaper side and a more expensive one to the other
side preserves the comparison, and comparisons of disjoint sets are transitive.
There are $399\,356$ of these for each agent. The others were found during the
search. When the SAT solver proposed an assignment, we used linear programming
to look for costs realizing it. When there were none, we extracted at most ten
comparisons $i(X_k)<i(Y_k)$ that cannot hold together. Each such list gives one
clause. There are $3754$ lists,
and each is used for all three agents. Each comes with nonnegative integer
weights $w_k$, not all zero, such that $\sum_k w_k(\mathbf 1_{Y_k}-\mathbf
1_{X_k})\le0$ in every coordinate. Such
weights show that no nonnegative costs satisfy all the comparisons at once.

\paragraph{The case split.}
We number the chores in increasing order of cost for $C$. The search is
divided into $407$ cases, each fixing between $5$ and $19$ variables. In each case the clauses are
contradictory. One more computation confirms that the cases are exhaustive: every assignment satisfying
the clauses would belong to one of them. So no assignment satisfies all the clauses, which proves
Theorem~\ref{thm:nine}.

\paragraph{Checks.}
For each of the $407$ cases, and for their exhaustiveness, the SAT
solver CaDiCaL~\cite{Ca}, version 3.0.1, wrote a certificate in the LRAT
format~\cite{LRAT}. The $408$ certificates were checked by running a compiled
checker. Lean proves that, whatever bytes this checker reads, a formula that it accepts is unsatisfiable. Lean also derives the
clauses from the definitions of Section~\ref{sec:starts}, checks the lists above with their weights,
and proves $Q(9)$ under one hypothesis, that for each of the $408$ formulas, one for each case and one for
their exhaustiveness, there are bytes that the checker accepts. So Theorem~\ref{thm:nine} depends on Lean and on the
compilation and execution of the checker, and not on the solver or on the way in which the lists and the
cases were found. The certificates take about $15$ gigabytes. The accompanying files contain their
record and the program that produces them again.

\paragraph{Open questions.}
We do not know whether $Q(10)$ holds. It would give thirteen chores. We have not attempted this
computation. For nine chores the certificates took about seven hours of processor time. Whether three agents
with additive costs have an EFX allocation for every number of chores remains open.

\appendix
\section{Putting chores back}

\paragraph{One chore.}
We prove (R1). Let $h$ be a cheapest chore for $A$ and for $B$. By (F2) we may
suppose that $A(h)=B(h)=0$. Let $S,T,U$ be the piles of $A,B,C$ in an EFX
allocation of the other chores. In each case below everybody receives a cheapest
pile, or keeps the old one and accepts it by (F1).

If $A$ or $B$ holds a cheapest pile, add $h$ to it. Suppose that neither does. If
$U$ is cheapest for neither of them, then $T$ is cheapest for $A$ and $S$ for $B$.
Exchange these two piles and add $h$ to one of them. Otherwise we may suppose that
$U$ is cheapest for $A$. Let $C$ take a cheapest pile among $S$, $T$ and
$U\cup\{h\}$. If $C$ takes $U\cup\{h\}$, then $A$ and $B$ keep $S$ and $T$. If $C$
takes $S$, give $U\cup\{h\}$ to $A$ and leave $T$ to $B$. If $C$ takes $T$, let $B$
take the cheaper of $S$ and $U\cup\{h\}$, which is cheapest for $B$ because $T$ was
not, and give the other one to $A$.

\paragraph{Three chores.}
We prove (R2). Call $C$ the agent $d$ and $A,B$ the other two. Write $a,b,c$ for
$g_A,g_B,g_C$. Here $S,T,U$ are the piles of $A,B,C$ in the given allocation of
the other chores, so that $U$ is cheapest for $C$. If $A$ and $B$ both pointed to
$C$, then $C$ and one of them would point to each other. So we may name $A$ and
$B$ so that $A$ points to $B$. If $B$ points to $A$, we speak of a \emph{pair}.
Otherwise $B$ points to $C$, so $C$ does not point to $B$ but to $A$, and we
speak of a \emph{cycle}. Thus $A(b)\le A(c)$, and
\[
B(a)\le B(c)\ \text{ in a pair},\qquad
B(c)\le B(a)\ \text{ and }\ C(a)\le C(b)\ \text{ in a cycle}.
\]

By (F2) we may suppose that $A(a)=B(b)=C(c)=0$. We write $S+ab\mid T\mid U+c$ for the allocation giving $S\cup\{a,b\}$ to $A$, $T$
to $B$ and $U\cup\{c\}$ to $C$. In the allocations below everybody receives a
cheapest pile for these costs, by the inequalities just stated and those of the case, or else $A$ receives $S$ or $B$
receives $T$, with nothing added, which they accept by (F1). There is one
exception, marked $(*)$. As in Proposition~\ref{prop:second}, we often \emph{let $C$
choose}: $C$ takes a cheapest pile in a partition of all the chores but $c$ and
adds $c$ to it, and we say how $A$ and $B$ share the other two.

If $A(S)\le A(U)$ and $A(S)+A(b)<A(T)$, take $S+ab\mid T\mid U+c$. Otherwise,
if Case~2 below fails, then $A(U)<A(S)$ and Case~1 holds.

\paragraph{Case 1: $A(U)\le A(S)$ and $A(U)+A(b)\le A(T)$.}
Let $C$ choose in $S\mid T\mid U+ab$. If $C$ takes $S$ or $U+ab$, we have
$U+ab\mid T\mid S+c$ or $S\mid T\mid U+abc$. Suppose that $C$ takes $T$, so that
$C(T)\le C(S)$, and look at the smallest of $B(U)+B(a)$, $B(S)$ and $B(T)+B(c)$.

If it is $B(U)+B(a)$, take $S\mid U+ab\mid T+c$.

If it is $B(S)$ and $A(U)+A(b)\le A(S)$, take $U+ab\mid S\mid T+c$. If it is $B(S)$
and $A(S)<A(U)+A(b)$, let $C$ choose in $S+b\mid T\mid U+a$. As $C(T)\le C(S)$, we
may suppose that $C$ takes $T$ or $U+a$, and we have $U+a\mid S+b\mid T+c$ or
$S+b\mid T\mid U+ac$~$(*)$. In the latter, deleting $b$ leaves $A$ with $A(S)$, and
deleting $h\in S$ leaves at most $A(U)+A(b)$, because $A$ accepted $S$ in the old
allocation. Both are at most $A(T)$ and $A(U)+A(c)$.

If it is $B(T)+B(c)$ in a pair, take $S\mid T+ab\mid U+c$. Here
$B(T)+B(a)\le B(T)+B(c)\le B(S)$ and $B(T)\le B(U)$. If it is $B(T)+B(c)$ in a cycle,
let $C$ choose in $S\mid T+b\mid U+a$. As $C(U)+C(a)\le C(T)+C(b)$, we may suppose
that $C$ takes $S$ or $U+a$, and we have $U+a\mid T+b\mid S+c$ or
$S\mid T+b\mid U+ac$.

\paragraph{Case 2: $A(T)$ is at most $A(S)+A(b)$ and $A(U)+A(b)$.}
Look at the smallest of $B(S)$, $B(T)+B(a)$ and $B(U)+B(c)$. If it is $B(S)$, take
$T+a\mid S+b\mid U+c$. If it is $B(T)+B(a)$, take $S\mid T+ab\mid U+c$. Suppose that
it is $B(U)+B(c)$. In a pair, $B(U)\le B(T)$ and $B(U)+B(a)\le B(S)$, and Case~1
applies after exchanging $A,a,S$ with $B,b,T$. It remains to treat the cycle.

\paragraph{Case 2 in a cycle, when $B(U)+B(c)$ is the smallest.}

If $C(S)\le C(U)+C(a)$, take $T+a\mid U+b\mid S+c$. Here $C(S)$ is at most
$C(T)+C(a)$ and $C(U)+C(b)$. Suppose now that $C(U)+C(a)<C(S)$, and look at the
smallest of $B(T)$, $B(U)+B(a)$ and $B(S)$.

If it is $B(T)$, take $S\mid T+b\mid U+ac$. Here $C(U)+C(a)\le C(T)+C(b)$.

If it is $B(U)+B(a)$, let $C$ choose in $S\mid T\mid U+ab$. We have
$T\mid U+ab\mid S+c$, $S\mid U+ab\mid T+c$ or $S\mid T\mid U+abc$.

If it is $B(S)$ and $C(U)+C(a)\le C(T)$, take $T\mid S+b\mid U+ac$. If it is $B(S)$
and $C(T)<C(U)+C(a)$, then $C(T)$ is also less than $C(S)$ and $C(U)+C(b)$.
Recall that $B(U)\le B(S)\le B(T)$. According to the smallest of $A(U)$, $A(S)$ and $A(T)+A(c)$, take
$U+a\mid S+b\mid T+c$, $S+a\mid U+b\mid T+c$ or $T+b\mid S\mid U+ac$. This proves
(R2).

\section*{Verification and use of AI}

Fabien Stepho directed the investigation. AI agents using Claude Opus~5.6
(Anthropic) developed the results and proofs, wrote the paper, the programs and
the Lean proofs. GPT-6.3 Astra (OpenAI) proposed the proof of (R1) and the grouping of the cases in the
proof of Proposition~\ref{prop:second}. Separate agents using Claude Opus~5.6 checked the
proofs, examples and references, and compared the formal statements with the paper. GPT-6.3 Astra
reviewed the paper and audited the Lean proofs. The author personally reran the Lean verification.
No human verification
of the written proofs, of their translation into Lean or of the programs is claimed.

Lean~4 with Mathlib proves the numbered statements, the appendix and the examples of this paper from the standard axioms,
Theorems~\ref{thm:nine} and~\ref{thm:twelve} under the hypothesis stated in Section~\ref{sec:nine}, that the checker accepts
the $408$ certificates. Lean's kernel and con-ron checked the same proof export. The proofs and the
accompanying files are at
\href{https://github.com/fstepho/efx-chore-insertion-three-agents-lean/tree/v1.0.0}{github.com/fstepho/efx-chore-insertion-three-agents-lean}, version 1.0.0.

\end{document}